\documentclass[11pt,a4paper]{article}

\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

\ResearchSetup{Power reserves for electric vehicle charging}{Adrián Castro}{Power reserves for electric vehicle charging}{Operations research}{Preprint}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\TS}{\mathcal T}
\newcommand{\Sec}[1]{Section~\ref{#1}}
\newcommand{\Thm}[1]{Theorem~\ref{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv~\nolinkurl{#1}}}}
\begin{document}
\ResearchOpening
\begin{abstract}
A charging plan can meet a power limit on average even when every
implementation exceeds it. We ask how much extra power suffices when
each vehicle must receive an exact energy and can be off or charge
within a continuous positive band. Averages are taken over complete
schedules for each vehicle.

For equal time slots, let $E_i$ denote energy divided by slot duration
and $a_i$ the minimum positive rate. We construct a schedule with
aggregate increase at most $(1-q_t)b_t$ in slot $t$, where $b_t$ is
the largest $E_i/\lfloor E_i/a_i\rfloor$ among vehicles available there.
The nonnegative weights $q_t$ may be prescribed with sum at most one.
The algorithm runs in polynomial time for rational inputs. It can lower
an individual rate that was already legal. Preserving individual means
can prevent this sharper bound.

Over all planning limits and fleets with minimum rates at most $m$, the
least uniform reserve for $T$ slots is $2m(1-1/T)$. We characterize all
such universal reserve profiles and recover sufficiency independently
by classical prefix rounding. In a local replay of 40 modeled workplace
days, the reserve tests avoided none of the 49 solver calls left by
simple scheduling rules. Operational savings remain unproved.
\end{abstract}

\section{How much capacity should be held back?}\label{sec:question}

A car needs $1.9$ kWh in four one-hour slots. When on, it must draw between
$1$ and $2$ kW. It can take all the energy in any one slot. Averaging the
four choices gives $0.475$ kW throughout. Every implementable schedule
has a peak of $1.9$ kW, since two active slots would already deliver at
least $2$ kWh. The gap is $1.425$ kW. What happens when many such
choices compete for the same slots?

Let $\TS$ consist of $T\ge1$ explicitly listed slots of equal duration in
chronological order. Divide each energy by
the common duration, so that a row of powers sums to $E_i$. Vehicle $i$ has
a known, possibly nonconsecutive availability set $A_i\subseteq\TS$ and a band $0<a_i\le U_i$. Its legal rows are
\[
 S_i=\left\{y\in\mathbb R^{\TS} \ \middle|\
 \sum_t y_t=E_i,\quad y_t\in\{0\}\cup[a_i,U_i]\ (t\in A_i),\quad
 y_t=0\ (t\notin A_i)\right\}.
\]
Power is constant in each slot. Stopping and restarting between slots is
allowed. We assume individual feasibility and drop zero demands, whose
only schedule is zero. An empty fleet requires no reserve. Otherwise put
\begin{equation}\label{eq:constants}
 k_i=\lceil E_i/U_i\rceil,\qquad
 f_i=\lfloor E_i/a_i\rfloor,\qquad B_i=E_i/f_i,\qquad m=\max_i a_i.
\end{equation}
Individual feasibility amounts to $k_i\le\min(f_i,|A_i|)$, since $k_i$
equal rates then suffice. We do not truncate $f_i$ at $|A_i|$. Thus
$a_i\le B_i\le U_i$ and $B_i<(1+1/f_i)a_i\le2a_i$. Define
$b_t=\max_{i:\,t\in A_i} B_i$, with empty maximum zero, and $B=\max_i B_i$.

A plan chooses an average $x_i$ of complete rows in $S_i$ for each
vehicle. Different vehicles may use different mixtures. There is no
requirement that the choices can already be combined into a schedule
under the station limit. Replacing the positive band by $[0,U_i]$
can admit points outside this hull (\Sec{sec:hull}).

\begin{theorem}[Rounding a fleet]\label{thm:main}
Let $x_i\in\co S_i$ and $q_t\ge0$ with $\sum_{t\in\TS}q_t\le1$.
There are $y_i\in S_i$ with
\begin{equation}\label{eq:round}
 \sum_i y_{it}\ \le\ \sum_i x_{it}+b_t(1-q_t)
 \qquad (t\in\TS).
\end{equation}
For rational input a schedule can be constructed in polynomial time.
If only planning capacities $C_t$ are given, a mixture with
$\sum_i x_{it}\le C_t$ can first be found or ruled out in polynomial time.
\end{theorem}

With $q_t=1/T$ a uniform reserve of $B(1-1/T)\le2m(1-1/T)$ suffices.
Putting all weight on one slot protects it from any increase. This is
a one-sided aggregate guarantee. Individual means may change. The band
can be narrow, even a single positive rate.

\begin{theorem}[Universal profiles]\label{thm:profile}
Fix $T\ge1$ and $m>0$. Call $r\in\mathbb R^T_+$ universal if,
for \emph{every} $C\in\mathbb R^T_+$ and \emph{every} individually
feasible fleet with $a_i\le m$, the following implication holds.
If some $x_i\in\co S_i$ satisfy $\sum_i x_{it}\le C_t$ for all $t$,
then some $y_i\in S_i$ satisfy $\sum_i y_{it}\le C_t+r_t$ for all $t$.
A profile is universal if and only if
\begin{equation}\label{eq:universal}
               \sum_{t\in\TS}\pos{1-r_t/(2m)}\le1.
\end{equation}
In particular the least uniform reserve is $2m(1-1/T)$, and the least
multiple of $m$ valid over all horizons is $2$. The characterization holds
even if fleets are restricted to $U_i\ge2a_i$ for all $i$.
\end{theorem}

For a \emph{fixed} planning vector the condition need not be necessary.
At $C=(1,0)$ nonnegativity forces every row in the support of a feasible
mixture to use only the first slot. Exact energy fixes that row, so zero
reserve suffices for every fleet admitted there.

\paragraph{Using the result.}
Let $L_t$ be the physical limit after other loads have been removed.
Choose a sufficient $r$ and plan under $C_t=L_t-r_t\ge0$. Success gives a
schedule within $L$. Failure at reduced capacity is inconclusive. Failure
of the mixture test at $L$ itself rules out every legal schedule.
\Sec{sec:profiles} proves \Thm{thm:profile} and gives a single flow
test that chooses the profile as well.

\subsection{Which part needs a new argument?}\label{sec:related}

\paragraph{Rounding jobs.}
Regard the slots as machines. When every $f_i=1$, each demand
is an indivisible job of size $E_i=B_i$. Shmoys and Tardos
\cite[Theorem 2.1]{st} bound overload by a job size. More precisely,
Shchepin and Vakhania \cite[Consolidation Theorem 1]{sv} already give
the additive peak bound $(1-1/T)$ times the largest processing time
for an acyclic assignment. Here each job has the same size on its
eligible machines, so one can first cancel cycles of fractional work
without changing any machine load. The factor $1-1/T$ is also present
in a lattice proximity result \cite[Theorem 3.4]{murota} and in
matroidal scheduling on identical machines \cite[Theorem 6]{berczi}.

The lattice result applies directly after scaling a common fixed rate
to one. General bands can have holes. For $(E,a,U)=(3,2,4)$ the point
$(1,1,1)$ is integral and belongs to the hull, but is illegal.
Assignment results for fixed items, including matroidal variants
\cite[Theorems 21 and 23]{bamas}, need a representation of each row by
such items. Even allowing equal pieces to share a slot can fail at the
desired reserve (\Sec{sec:alternative}).

\paragraph{Rounding counts.}
The two-order result of Knuth \cite[Theorem 1]{knuth}, unbiased matrix
rounding \cite[Theorem 2]{doerr} and the utility guarantee of Budish
et al.\ \cite[Theorem 9]{budish} explain why controlling prefix counts
is useful. In \Sec{sec:alternative} we first reduce a band to increments
whose size depends on the given average. Applying known rounding machinery
then gives the upper direction of \Thm{thm:profile}. Our main point is
the smaller energy-dependent scale in \Thm{thm:main}, with simultaneous
unequal allowances. The proof repairs a row even if it must decrease
a saturated rate. This can be essential when every mean-preserving
lottery fails at that scale.

\paragraph{Charging models.}
Alinia et al.\ \cite[model (3)]{alinia} study commitments with rates down
to zero. A positive threshold for a single vehicle appears in
\cite[problem (P)]{schoot18} and more general disjoint intervals in
\cite[Theorem 1]{schoot25}. Danner et al.\ \cite[eqs.~(9)--(11)]{danner}
model disaggregation with thresholds and energy intervals.
Cavalcanti Lauro et al.\ \cite[pp.~9:3--9:6]{lauro} establish hardness for
a fleet service problem with minimum rates. Saner \cite[Sec.~II]{saner}
optimizes one control period. Here every individual promise must be met
exactly over the horizon.

For continuous rates from zero, permutahedra \cite[Theorems 1--3]{permu},
generalized polymatroids \cite[Theorems 1--3]{poly} and flows
\cite[Theorem 9]{wins} describe aggregation or scheduling. In our model
convex geometry describes only the averages. A related semicontinuous
transportation problem has expandable supply and one-sided demand
\cite[Sec.~5]{angulo}. General resource contraction in mixed-integer
models \cite[eq.~(6)]{vujanic} can cost the number of coupling constraints
times a full local range. The bound here is independent of fleet size
and remains bounded as the number of slots grows.

\section{Complete schedules and their averages}\label{sec:hull}

\paragraph{One row and two layers.}
Suppress $i$ and use the $n=|A|$ available positions.
Give $a$ to each of $k$ slots. Fill the remaining $E-ka$ in these slots
in order, up to $U$ per slot. The resulting decreasing vector $w$ has
$k$ positive entries, with prefix sums
\begin{equation}\label{eq:F}
 F(j)=\min\{jU,\ E-(k-j)_+a\}\qquad(0\le j\le n).
\end{equation}
For a vector $z$ and a set $D$, write $z(D)=\sum_{t\in D}z_t$.

\begin{lemma}\label{lem:row}
The hull of the legal rows is the convex hull of the permutations of
$w$. For a row $x$ of sum $E$, two equivalent tests are
\begin{align}
  & x(D)\le F(|D|)\quad(D\subseteq A),\label{eq:sets}\\
  & 0\le x_t\le U,\qquad \sum_t\min(a,x_t)\ge ka. \label{eq:small}
\end{align}
It is also the set of sums of two nonnegative layers with respective
masses $ka,E-ka$ and per-slot bounds $a,U-a$.
\end{lemma}

\begin{proof}
Every legal row uses at least $k$ slots, so at least $(k-j)_+a$ is
outside any $j$ slots. This proves \eqref{eq:sets}. Conversely, for any
linear functional order its coefficients $c_1\ge\cdots\ge c_n$, relabelling
$x$ accordingly. Summing by parts gives
\[
 c^\top x=c_n E+\sum_{j<n}(c_j-c_{j+1})\sum_{u\le j}x_u
 \ \le\ c_n E+\sum_{j<n}(c_j-c_{j+1})F(j)=c^\top w .
\]
Thus no linear functional separates $x$ from the convex hull of the
permutations. This is the majorization criterion of Rado
\cite[p.~88]{chong}, including ties. Every permutation is legal.

The singleton and complement bounds give $0\le x_t\le U$. Apply
\eqref{eq:sets} to the positions with $x_t\ge a$ if there are fewer than
$k$ of them. The remaining mass gives \eqref{eq:small}. Conversely,
\eqref{eq:small} forces at least $(k-j)_+a$ outside any $j$ positions.

Each permutation has the two-layer representation by construction.
Any sum of such layers has mass at most
\[
 a\min(j,k)+\min\{j(U-a),E-ka\}=F(j)
\]
on $j$ slots. Convexity now gives both inclusions.
\end{proof}

\paragraph{The planning test.}
Create a source arc supplying each nonempty layer and an arc from that
layer to every available slot with its per-slot bound. Slot $t$ sends
at most $C_t\ge0$ to the sink. Saturating all supplies is equivalent
to feasibility of the mixtures. Define the mass forced into $S$ by
\begin{equation}\label{eq:D}
 D(S)=\sum_i\bigl(E_i-F_i(|A_i\setminus S|)\bigr).
\end{equation}
For a cut with exactly the slots $S$ on the source side, minimizing over
the side of each layer charges the smaller of its supply and its capacity
towards the other slots. By Lemma~\ref{lem:row}, the minimum cut for this
$S$ has capacity $C(S)+\sum_i E_i-D(S)$. The max-flow min-cut theorem
therefore gives
\begin{equation}\label{eq:H}
 D(S)\le C(S)\quad(S\subseteq\TS),\qquad
 H=\max_{\varnothing\ne S\subseteq\TS}\frac{D(S)}{|S|},
\end{equation}
where $H$ is the smallest flat capacity admitting mixtures. A tight set
and a saturating flow certify its value. With a fixed nonnegative
background $g_t$ include $g(S)$ in the numerator.

\paragraph{Finding the peak exactly.}
Start at $p=\max_t g_t$, using zero background if none is given.
Test $C_t=p-g_t$. After a failed flow take the slots $S$ reachable
from the source in the residual network and set
\[
                  p'=\frac{D(S)+g(S)}{|S|}.
\]
Indeed $S$ maximizes $D(S)+g(S)-p|S|$, with strictly positive value.
Thus $S\ne\varnothing$ and $p<p'\le H$ for the peak including $g$.
At $p'$ its excess is zero. If another set $S'$ has positive excess
there, it must have $|S'|<|S|$. Otherwise its excess at $p$ would
have exceeded that of $S$. At most $T$ failed tests precede the
first feasible flow, which attains the lower bound.

\paragraph{Why the ordinary flow can fail by an arbitrary amount.}
Take $N$ rows on two slots, each with $E=6$, $a=2$, $U=5$. The box
relaxation permits $(5,1)$ for each row and fits $(5N,N)$. A legal
row must use both slots, so the second slot needs at least $2N$.
This extra $N$ grows while $m$ stays fixed. Even with a flat station limit,
a fixed background $(0,4N)$ gives box peak $5N$ and true peak $6N$,
the latter attained by $(4,2)$ per vehicle.

\paragraph{Exact feasibility.}
Adapt 3-Partition as in \cite[p.~9:6]{lauro}. Given $3s$ integers
$D/4<v_i<D/2$ of total $sD$, use $s$ slots of capacity $D$, full
availability, $E_i=a_i=v_i$ and $U_i=2v_i$. A uniform mixture fits.
Each row must use one slot, so the fleet fits exactly when a partition
into triples of sum $D$ exists. Exact decision remains strongly NP-hard
even for these wide bands.

\section{Constructing an implementation}\label{sec:proof}

We prove \Thm{thm:main}. First change the individual averages without
changing any column total. This removes cycles among the positions that
may need extra capacity. Then assign upper bounds to those positions
and repair the rows independently.

\subsection{Which positions can exchange mass?}

A vertex of the layer flow can project to a nonvertex of the row hulls
with prescribed column sums. Take two identical rows on three slots,
each with $(E,a,U)=(5,2,4)$. Give each row layers $(2,2,0)$ and $(0,0,1)$.
The layers are fixed by their zero entries, supplies and bounds, so this is
a vertex even before imposing totals $(4,4,2)$. Both projected rows are
$(2,2,1)$. Their generator is $(3,2,0)$. Adding
$(\varepsilon,-\varepsilon,0)$ to one row and subtracting it from the
other preserves all projected constraints for small $|\varepsilon|$.
We work directly with the rows.

Leave legal rows unchanged. In an illegal row sort the positive entries as
$x_1\ge\cdots\ge x_s>0$. Then $s>k$ by \eqref{eq:small}, since some
positive entry contributes less than $a$. Take
\[
 h=\max\{j:0\le j<k,\ x_1+\cdots+x_j=F(j)\}.
\]
Write $P$ for the first $h$ positions and $R$ for the remaining positive
positions, called the tail. The zero positions will stay zero.
When $h>0$, $x_h\ge w_h\ge a$ by the bound at $h-1$. Also
$x_{h+1}<w_{h+1}\le w_h$ since the next prefix is slack.
Thus ties cannot change the partition. Put $X=x(P)$. In particular,
\begin{equation}\label{eq:head}
 X=F(h)\ge hE/k\ge hB_i ,
\end{equation}
where the first inequality uses the decreasing order of the $k$
positive entries of $w$.

The restriction to $P$ belongs to the permutation hull of $w_1,\ldots,w_h$.
The restriction to $R$ belongs to that of $w_{h+1},\ldots,w_s$. Indeed,
subtract $F(h)$ from the subsequent prefix bounds and use the exact
total at $s$. Conversely one may combine any two such restricted rows
by taking products of their convex combinations of permutations.
All nonempty proper subset bounds inside $R$ are strict. For lengths
below $k-h$ this follows from maximality of $h$, and for larger lengths
from positivity up to $s$. A subset of a given size is bounded by the
largest prefix of that size. This argument also covers repeated values
inside either part.

\subsection{Eliminating cycles}\label{sec:cycles}

Join each illegal row to the slots of its tail in a bipartite graph.
On a simple cycle, traverse each row from a donor slot $u$ to a receiver
$v$. Moving the same small amount in every such row preserves all
column sums. Either direction is possible by strictness inside the tails.
In particular a vertex of the \emph{projected} system at fixed totals
has no such cycle.

A vertex computation is unnecessary. In a row the increasing inequalities
are precisely those for subsets containing $v$ and omitting $u$. Let
$M_j$ be the sum of the $j$ largest entries in $R\setminus\{u,v\}$,
with $M_0=0$. The largest allowable step in the row is
\begin{equation}\label{eq:step}
 \min_{1\le j<|R|}
   \bigl(F(h+j)-F(h)-x_v-M_{j-1}\bigr).
\end{equation}
The last term in this minimum is $x_u$ since $s-1\ge k$. Take the
smallest step over the cycle and recompute the affected tails.
This preserves membership by the product argument above.

At least one new bound is tight. The old tight set $P$ retains its
mass, so the sorted prefix of that length is still tight. No new
support position appears. In a row attaining the step, either the row
becomes legal, the tight prefix grows, or a tight set of size at least
$k$ now contains the entire mass and the donor vanishes. Hence no tail grows in cardinality and at least one shrinks or
disappears. In at most $\sum_i|A_i|$ steps
we have a forest. Denote the changed rows again by $x_i$.

\subsection{How far can one row be repaired?}

The following lemma permits a total reduction of $B_i$ in the extra
allowances assigned to the tail. A coordinate of the tight prefix may
decrease. Requiring that prefix to remain fixed can invalidate the bound.

\begin{lemma}[Local repair]\label{lem:local}
Use $P,R,X$ for an illegal row as above and put $\beta=E/f$.
For any $d_t\ge0$ on $R$ with $\sum_{t\in R}d_t\le\beta$, a legal row
exists under the caps
\begin{equation}\label{eq:local}
 c_t=\begin{cases}
  x_t & t\in P,\\
  \min\{U,x_t+\beta-d_t\}&t\in R,\\
  0&\text{otherwise}.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
It suffices to find at most $f$ positions with $c_t\ge a$ and total
capacity at least $E$. Give each $a$ and distribute the remaining mass
up to its cap. All prefix positions are eligible.

Write $W=\{t\in R:x_t\ge d_t\}$ and $J=R\setminus W$.
Each cap in $W$ is at least $\max(x_t,\beta)$. If $|W|\ge f-h$,
take $P$ and any $f-h$ positions in $W$. Their caps sum to at least
$h\beta+(f-h)\beta=E$ by \eqref{eq:head}.

Otherwise take $P\cup W$. There is room for one more position.
Suppose the caps so far do not suffice. Then $J$ is nonempty and the
shortfall is at most
\[
 \ell=x(J)<d(J)\le\beta.
\]
Every $t\in J$ has $c_t\ge\ell$, since $\beta-d_t$ covers
$x(J\setminus\{t\})$ and $U\ge\beta$. Hence any eligible position in
$J$ finishes the construction.

If all these caps are below $a$, then $\ell<a$. A position $t\in W$
whose cap is below $U$ would have added $\beta-d_t\ge d(J)>\ell$
to its old value, enough to cover the shortfall. Consequently every cap
in $W$ equals $U$. The assumed shortage implies $E-X>|W|U$.
But $E-X$ is the sum of the last $k-h$ positive entries of $w$,
so $E-X\le(k-h)U$. Thus $h+|W|\le k-1$. Now \eqref{eq:small} gives
\[
  ka\ \le\ \sum_t\min(a,x_t)
      \ \le\ (h+|W|)a+x(J)\ <\ ka,
\]
a contradiction. This also covers $W=\varnothing$.
\end{proof}

Computationally, take the largest $f$ eligible caps, or all if fewer.
The proof guarantees their sum is sufficient. No subset search is needed.

\paragraph{Why the prefix may have to fall.}
For $(E,a,U)=(6,2,3)$ take $x=(3,5/2,1/2)$.
The first position is the tight prefix and $\beta=2$.
Reductions $(8/5,2/5)$ on the tail give caps $(3,29/10,21/10)$.
Holding the first entry at 3 leaves 3 to deliver. Neither remaining cap
can take 3, and two active entries need at least 4. Lowering the first
entry permits $(2,2,2)$. The tight prefix is fixed during cycle removal
only.

\subsection{Distributing the increases}\label{sec:tree}

Root every nontrivial component at a slot. Let $Q_v$ be the sum of the
$q_t$ at slots in the subtree of vertex $v$, including $v$ if it is a
slot. For row $i$ with parent slot $p$, apply Lemma~\ref{lem:local} with
\[
 d_p=B_i(1-Q_i),\qquad d_t=B_i Q_t
 \quad\text{for each child slot }t.
\]
These numbers are nonnegative and sum to $B_i$ because the child
subtrees partition the slots below the row. At slot $t$, each child
row $i$ can add at most $B_i Q_i$. Their total increase is at most
$b_t(Q_t-q_t)$. A parent row, if present, adds at most $b_t(1-Q_t)$.
A root slot has no parent and $Q_t\le1$. For any slot all other
contributions stay fixed or fall. Addition proves
\eqref{eq:round}, including roots and isolated slots, since cycle
elimination preserved the initial column totals. In fact one may choose
the $q_t$ after elimination with sum at most one \emph{in each tree}.

\paragraph{A two-row example.}
Take $a=2$, $U=4$, $E=3$ in both rows and allow slots $\{1,2\}$ and
$\{2,3\}$ respectively. The averages $(2,1,0)$ and $(0,1,2)$ have
flat aggregate 2. Root the tree at slot 2 and use $q_t=1/3$. Each
row has $\beta=3$ and assigns reductions 2 at the root and 1 at its
outer slot. Its caps are therefore 2 at the root and 4 outside.
The rows take 3 at their respective outer slots. The resulting peak
is 3, necessarily optimal because each row must use a single slot.
The guaranteed upper bound here is 4.
Figure~\ref{fig:tree} shows how the bound is shared.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(384,64)
\small
\put(28,31){\circle{20}}
\put(28,31){\makebox(0,0){1}}
\put(88,21){\framebox(44,20){Row $A$}}
\put(192,31){\circle{20}}
\put(192,31){\makebox(0,0){2}}
\put(192,52){\makebox(0,0){\textit{Root}}}
\put(252,21){\framebox(44,20){Row $B$}}
\put(356,31){\circle{20}}
\put(356,31){\makebox(0,0){3}}
\put(38,31){\line(1,0){50}}
\put(132,31){\line(1,0){50}}
\put(202,31){\line(1,0){50}}
\put(296,31){\line(1,0){50}}
\put(63,41){\makebox(0,0){$+2$}}
\put(157,41){\makebox(0,0){$+1$}}
\put(227,41){\makebox(0,0){$+1$}}
\put(321,41){\makebox(0,0){$+2$}}
\put(28,7){\makebox(0,0){$2\to3$}}
\put(192,7){\makebox(0,0){$2\to0$}}
\put(356,7){\makebox(0,0){$2\to3$}}
\end{picture}
\caption{Two rows share a slot. Edge labels give the allowable increases
in power units for $q_t=1/3$. The center slot receives two allowances of
one unit each. Below each slot are the original and implemented loads.}
\label{fig:tree}
\end{figure}

\paragraph{Complexity.}
The network has at most two layers per row and at most twice as many
layer-to-slot arcs as listed incidences. Use polynomial-time maximum
flow. Sort each affected tail once for \eqref{eq:step} and scan the
prefix sums. Graph search and sorting take
$O(M\log(2M))$ operations per cycle for
$M=T+\sum_i |A_i|$. The final tree pass and cap selections are
polynomial as well. On rational input multiply the data, including any
supplied averages, by a common denominator of polynomial bit length.
An integral flow exists on this scale and each cancellation uses an
integer slack. Row entries stay bounded by the scaled upper rates.
Only the final tree pass needs the fractions $E_i/f_i$ and sums of the
input weights. Their bit lengths and those of the final allocations are
polynomial in the explicit input size. This completes the proof of
\Thm{thm:main}.

\section{Sharpness and the choice of a reserve}\label{sec:profiles}

\subsection{The worst fleet for a prescribed profile}

Condition \eqref{eq:universal} is equivalent to $r(S)\ge 2m(|S|-1)$
for every nonempty $S\subseteq\TS$. The maximum of
$|S|-r(S)/(2m)$ over all subsets is the sum of the positive parts in
\eqref{eq:universal}. A proper subset can be decisive.
The converse below chooses both availability and planning capacities.

\begin{proof}[Proof of \Thm{thm:profile}]
Take $q_t=(1-r_t/(2m))_+$ in \Thm{thm:main}. This gives
$b_t(1-q_t)\le r_t$ for every fleet admitted under any $C$.

If the sum in \eqref{eq:universal} exceeds one, choose $p\in[m,2m)$
close enough to $2m$ that $Z=\sum_t(1-r_t/p)_+>1$.
Take one vehicle with $a=m$, $U=2m$, $E=p$ and
$A=\{t:r_t<p\}$. Every legal row uses a single slot in $A$.
Mix the choices with probabilities $\lambda_t=(1-r_t/p)_+/Z$
and set $C_t=p\lambda_t$. For every available slot,
\[
                 C_t+r_t=(p-r_t)/Z+r_t<p .
\]
Thus all choices fail. Slots with $r_t\ge p$ are deliberately outside
the availability set. If every slot must be used by some vehicle,
add a fixed one-slot vehicle at each omitted slot and increase its
planning capacity by exactly that load. All choices remain impossible.
If only rational instances are desired, first choose a positive
rational lower rate sufficiently close to $m$ from below. Strict
failure of \eqref{eq:universal} persists. Choose $p$ rational just
below twice that rate and approximate the probabilities by rationals
of sum one on the same support. The strict failures persist.

For a constant reserve, \eqref{eq:universal} reduces to
$r\ge2m(1-1/T)$. Its supremum over $T$ is $2m$.
At $T=1$ the required reserve is zero.
\end{proof}

\paragraph{A common bound on the energy scale.}
If the class is specified only by $B_i\le b$ for some $b>0$, the same
characterization holds with $b$ in place of $2m$. Sufficiency follows
from \Thm{thm:main}. For necessity use the preceding construction with
$p=a=b$ and $U=2b$. Here $f=1$, so $B_i=b$ exactly and no limit is
needed. This matches the common scale over that class. It does not
assert sharpness for every vector of incident maxima $b_t$.

\paragraph{Long demands.}
Fix a feasible triple $(E,a,U)$ and allow arbitrary horizon lengths.
The least uniform bound for fleets of this type is $\beta=E/f$.
For $T\ge f$ one vehicle can mix rotations of a schedule using $f$
slots at $\beta$, giving mean $E/T$ at each slot. Every legal schedule
uses at most $f$ slots, hence has peak at least $\beta$.
The necessary extra capacity tends to $\beta$, which is sufficient by
\Thm{thm:main}. More generally if $E_i\ge k_0a_i$ for an integer
$k_0\ge1$, the sharp multiplier of $m$ over all horizons is
$1+1/k_0$. The upper bound follows from \eqref{eq:constants}. Take
$a=m$, $U=2m$ and $E$ tending to $(k_0+1)m$ from below, then use
the same construction with $f=k_0$. These are suprema over horizons.
They need not be the best bounds for a specific fleet or the best
energy-specific constants at fixed $T$.

\subsection{Selecting the reserve in one flow}

A positive uniform reserve can fail at one slot that is already
full. A nonuniform profile can protect it. Use a common scale
$b\ge B$, for example $B$ or $2m$. Let $L_t\ge0$ denote the available
physical capacity.

\begin{proposition}\label{prop:pool}
A mixture fits $L_t-b(1-q_t)$ for some $q\ge0$ with
$\sum_t q_t\le1$ exactly when
\begin{equation}\label{eq:pool}
              D(S)+b(|S|-1)\le L(S)
                \qquad(\varnothing\ne S\subseteq\TS).
\end{equation}
One maximum flow determines the answer and, on success, a profile and
a mixture. For $b=2m$ this covers all universally sufficient profiles.
\end{proposition}

\begin{proof}
Summing over $S$ proves necessity. Let $N=\{t:L_t<b\}$ and
$g=b-\sum_{t\in N}(b-L_t)$. If $g<0$, then $N\ne\varnothing$ and the inequality for $N$ fails.
Otherwise give slot $t$ a direct sink arc of capacity $(L_t-b)_+$ and
access to a common node with sink capacity $g$. Arcs to that node may
have capacity greater than total demand.

For nonempty $S$, the cut condition for this network is
$D(S)\le \sum_{t\in S}(L_t-b)_++g$. It follows by monotonicity of $D$
and \eqref{eq:pool} on $S\cup N$. With no slots on the source side the
cut cannot obstruct the flow. For the resulting slot loads $z_t$, take
$q_t=(z_t+b-L_t)_+/b$. The direct arcs and the common node give
$\sum_t(z_t+b-L_t)_+\le \sum_{t\in N}(b-L_t)+g=b$, as required.
Finally any reserve above $b$ may be reduced to $b$ in this test.
For $b=2m$ apply \eqref{eq:universal}.
\end{proof}

For a flat site the least capacity certified at the common scale $b$ is
\[
             K_b=\max_{S\ne\varnothing}
                  \frac{D(S)+b(|S|-1)}{|S|}.
\]
It lies between $H$ and $H+b(1-1/T)$. This is an exact threshold
for the certificate. Feasible schedules can exist below $K_b$.

For example, let $L=(6,6,6)$. One vehicle must take 6 in the first
slot, with band $[1,6]$. A second needs 3 in any of the three slots,
with band $[2,5]$. Every positive uniform reserve fails in the first slot.
With $b=4$, the profile $(0,4,4)$ allows the mixture $(0,2,1)$ for the
second vehicle. Implementing it as $(0,0,3)$ fits $L$.

\section{What prefix rounding recovers}\label{sec:alternative}

There is a second route to the universal upper bound. Its limit clarifies
the role of the local repair. We give details because a fixed splitting
of a demand can lose feasibility.

\paragraph{Adaptive increments.}
For a single illegal average let $H_0=\{t:x_t\ge a\}$,
$J=\{t:0<x_t<a\}$, $s=x(J)$, $h=|H_0|$, $j=\lfloor s/a\rfloor$ and
$V=\min(U,2a)$. By \eqref{eq:small}, $h+j\ge k$. We represent $x$
as a fixed, coordinatewise allowed base plus fractions of one common
increment $p\le V$ on distinct positions. The fractions sum to an integer
$n$. Choosing \emph{any} $n$ of these positions gives a legal row.

If $s\le jV$, leave $H_0$ fixed and use $p=s/j$, $n=j$ on $J$ from
zero. Here $j>0$. Otherwise let $\delta=s-jV$. If the positive slacks
$V-x_t$ on $H_0$ sum to at least $\delta$, choose an inclusion-minimal
cover $I$ of this amount using positive slacks. Use zero base on
$J\cup I$, set $n=j+|I|$ and $p=(s+x(I))/n$, leaving the rest fixed.
Now $a\le p\le V$ and $n(V-p)<V-x_t$ for every $t\in I$ by minimality.
Hence $p$ dominates all selected means. In these two cases the fractions
are $x_t/p$ on the variable positions.

In the remaining case $V<U$ since $E\le(h+j)U$. Thus $V=2a$ and
$j=0$ since $s>jV$ and $s<(j+1)a$. Use $p=a$, $n=h$ on $H_0\cup J$,
with base $u=0$ on $J$ and a base $u$ on $H_0$ satisfying
\[
  \max(a,x_t-a)\le u_t\le\min(x_t,U-a),\qquad u(H_0)=E-ha.
\]
Relative to $x(H_0)-ha$, the lower endpoints add $\sum_{H_0}(2a-x_t)_+<s$.
The upper endpoints add $\sum_{H_0}\min(a,U-x_t)\ge s$ since $hU\ge E$
and $s<a$. Thus the base exists, and the fractions $(x_t-u_t)/a$ on
the variable positions have sum $h$. Both levels of each coordinate
are allowed.

\paragraph{Classical step.}
Order the rows by decreasing $p_i$. In each slot require every prefix
count to lie between the floor and ceiling of its fractional count.
Unbiased matrix rounding gives these counts with the prescribed
marginals for finite binary precision \cite[Theorem 2]{doerr} and for
rational matrices \cite{klein}. Fixed unit entries may be set aside.
The integer row sum is itself a prefix. In the terminology of Budish
et al.\ \cite[pp.~612--614]{budish}, the slots are recipients, each row
supplies $n_i$ copies valued at $p_i$, and a recipient can take at most
one copy of each type. Dummy objects of value zero can pad recipient
totals to integers. Their Theorem 9 bounds the range across outcomes.

For completeness a direct flow argument works also for real inputs.
Each row supplies $n_i$ units through unit arcs into its positions on the
slot chains. Each successive chain arc carries the corresponding
prefix sum to the next position or the sink, with the stated integer
bounds.
All arc bounds and supplies are integral. Given a nonintegral flow
$v$, take an integral flow $z$ in the minimal face containing $v$
and choose the largest $\lambda$ such that
$(v-\lambda z)/(1-\lambda)$ stays feasible. Here $0<\lambda<1$
and at least one previously slack arc bound becomes tight. Recursing
on the residual flow gives a finite distribution with mean $v$.

Between any two outputs, let $\Delta_j$ be the prefix count difference
through row $j$ in a slot. With $p_{N+1}=0$ after the $N$ variable rows,
the absolute load difference in that slot is at most
\[
           \sum_{j=1}^N(p_j-p_{j+1})|\Delta_j|\le p_1\le 2m .
\]
One can omit rows absent from the slot. A slot with no increments has
constant load. The original means are preserved. For a variable of range
at most $2m$, the probability $u$ of exceeding its mean by more than
$r<2m$, $r\ge0$, is less than $1-r/(2m)$. Indeed, if $u>0$ the conditional
excess is at most $(1-u)2m$ and strictly exceeds $r$. For $r\ge2m$ the
probability is zero. Under \eqref{eq:universal} a union bound leaves a
successful output.

\paragraph{Obstruction at the smaller scale.}
Take $a=40$, $U=160$, $E=236$ and $x=(160,19,19,19,19)$.
This is the average of four rows placing 160 first and 76 in one other
slot. Any lottery preserving the means must always place 160 first.
Since $76<2a$, every other position must range from 0 to 76 across the
lottery. Yet $B_i=236/5$, and even the required increase $76-19$
exceeds $B_i$. Lowering the first position gives, for instance,
$(156,40,40,0,0)$. Even at $q=0$, no outcome of a preserving
lottery meets \eqref{eq:round} here. A random upper envelope with means
$x$ that dominates a legal row in every outcome would have to equal it
almost surely. Its nonnegative slacks sum to zero in expectation.

\paragraph{Can one fix smaller pieces in advance?}
Consider ten identical vehicles with $(E,a,U)=(7,2,5)$ and
$x=(5,1,1)$, the average of $(5,2,0)$ and $(5,0,2)$.
Using five rows of each kind meets the aggregate $(50,10,10)$ exactly.
If each prescribed piece is itself legal and at most $B_i=7/3$, the
total 7 forces exactly three pieces, all equal. Even if pieces may
share a slot, at most two per row fit the first slot. For $q_t=1/3$
the last two slots must then absorb at least $10(7/3)$ although
\[
        20+2(1-1/3)(7/3)=208/9 < 210/9=10(7/3).
\]
Thus this assignment model can fail even with the stated allowance.
Nor can every row be repaired by increasing just one coordinate.
For $(6,2,3)$, average all placements of two 3s among four slots.
Every mean is $3/2$, and a legal row must increase at least two of
them. These examples exclude specific reductions. They leave open
other ways of using biased rounding.

\section{Finite checks and scheduling comparisons}\label{sec:data}

\subsection{Checks against enumeration}

We checked the construction against exact support enumeration.
For a fixed active set $R_i$ with $|R_i|a_i\le E_i\le |R_i|U_i$,
reserve $a_i$ on that set. The residual is ordinary transportation.
The mass forced into any $S$ by that row is
\[
             \max\{a_i |R_i\cap S|,\ E_i-U_i|R_i\setminus S|\}.
\]
Summing over rows and checking all slot subsets decides feasibility
at fixed supports. Minimizing the corresponding peak over support
tuples gives an exact reference without choosing a time or power grid
finer than the input.

On three slots enumerate bands $(1,1),(2,2),(2,3),(2,4),(2,7),(3,4)$
and $(3,8)$ in this order. Within each band take availability masks
1 through 7 (earliest slot in the low bit), then feasible positive
integer energies in increasing order. Test each unordered pair of the
283 types with repetition, in list order, on each background
$(0,0,0),(0,2,5),(5,1,1)$. In 120,558 instances the bound held.
The optimum exceeded $H$ in 25,937 instances. The largest observed
difference divided by $B$ was $2/3$.

\paragraph{Which implementation?}
To make peak comparisons determinate, we used these conventions.
\begin{enumerate}
\item Keep chronological order within each availability set, regardless
of input order. For each trial peak in \Sec{sec:hull}, clear its
denominator, start a new flow and take the first successful result.
Insert slot-to-sink arcs first. In input row order, create the lower
layer then any remaining layer. Insert each layer's supply arc followed
by its slot arcs. Use Dinic's algorithm with residual arcs in insertion
order, breadth-first levels and depth-first blocking paths.
\item Sort decreasing row entries with earlier slots first on ties.
Scan the tail graph by breadth first search starting at the earliest
unvisited incident slot. Visit rows in input order and slots in time
order. At the first edge to a previously seen neighbor other than the
parent, trace from the current vertex to its common ancestor with the
neighbor, down to the neighbor and back along the edge. Each row moves
mass from its preceding to its following slot. Rescan after each step.
\item Use the final search roots. Split unit weight equally among the
slots of each nontrivial tree, with zero elsewhere. Keep legal rows.
For each repair choose up to $f_i$ eligible caps in decreasing order,
earlier slots first on ties. Give each $a_i$, then fill in that same
order. Undo the scaling before measuring the peak.
\end{enumerate}

\paragraph{Sensitivity.}
A different allowed fill can change the peak even on the same support.
Take two fully available rows on three slots with $(E,a,U)=(8,3,8)$
and $(3,1,1)$. The second is fixed at one and $H=11/3$.
The first has equal caps $16/3$. Forward filling gives $(5,3,0)$ and
peak 6. The row $(4,4,0)$ gives peak 5, optimal since at most two
slots can carry the 8 units.

Table~\ref{tab:fills} fixes the flow, forest and chosen supports. To
level a row, visit the selected caps from smallest to largest. Take
the smaller of the cap and the remaining demand divided by the remaining
count. The minimum is respected since that average starts at least at
$a_i$ and cannot decrease. The new fills are diagnostic comparisons.

\begin{table}[htbp]
\centering
\caption{Three-slot enumeration, 120,558 instances. Changes are relative
to forward filling. Gains and losses count transitions into and out of
optimality.}
\label{tab:fills}
\begin{tabular}{lrrrr}
\toprule
Fill & Optimal & Peak changed & Gains & Losses\\
\midrule
Forward & 107,573 & 0 & 0 & 0\\
Level if all selected caps tie & 108,303 & 1,179 & 787 & 57\\
Level every repaired row & 102,840 & 10,991 & 801 & 5,534\\
\bottomrule
\end{tabular}
\end{table}

Further exact checks used 1,200 synthetic mixtures with 1,858 cycle
cancellations and 760,250 discrete tests of Lemma~\ref{lem:local}.
A separate piecewise linear check covered all real reductions on 16,408
illegal hull rows with one to five positive integer entries, integer
$1\le a\le4$ and $a\le U\le3a$. Of these rows, 9,284 had $f>|A|$.

\paragraph{Testing all mixtures on a finite family.}
We also searched directly for a violation of \eqref{eq:round} for
each of the 40,186 type pairs, without choosing a flow, a background
or a grid of $q$ values. Write $c_t=\sum_i x_{it}+b_t(1-q_t)$.
If no implementation fits $c$, every support tuple must have a
strictly violated subset bound from the start of this section.
Branch by selecting one such bound per tuple. For a sum of selected
inequalities let $w$ be the sum of their subset indicators. Order
the slots so $w_1\ge w_2\ge w_3$ and put $w_4=0$. Necessarily
\[
  w^\top c\ge
    \sum_{j=1}^3(w_j-w_{j+1})D(\{1,\ldots,j\})
    +\sum_t w_t b_t-\max_t w_t b_t .
\]
This follows from \eqref{eq:D} on nested sets and $\sum q_t\le1$.
If this lower bound reaches the sum of the alleged strict upper bounds,
the branch is impossible. Single bounds and sums of two or three
sufficed to rule out every branch. Halving the scale admits a violation
for one vehicle with $(E,a,U)=(3,2,4)$, uniform mean 1 and uniform
weights, since the resulting caps are all 2. These checks cover
bounded families and do not replace the proof.

\subsection{Alternative procedures}\label{sec:rules}

\paragraph{Simple rules.}
For positive integer inputs, start from zero separately for each of four
orders. Sort by increasing departure (one plus the latest available
index), decreasing energy, decreasing energy per available slot or
increasing $|A_i|-E_i/U_i$. Break ties by input order. Make a forward,
reverse and forward pass, retaining the best of the twelve schedules,
with first occurrence breaking ties.

For each replacement remove the old row and write $z_t$ for the current
load. Take up to $f_i$ available slots of least load, earlier slots first.
Find by binary search the least integer $p$ for which the caps
$\min(U_i,p-z_t)$ of at least $a_i$ on this list sum to at least $E_i$.
Start at those eligible caps and remove excess in reverse list order,
stopping at $a_i$ in each position. The other positions get zero.
For an initially empty site and $(7,1,3)$ on three slots this gives $(3,3,1)$.
A second row needing 2 only in the last slot leaves the peak at 3.

\paragraph{Restricted tree test.}
Direct rounding constructs one schedule at $H$ and compares its peak
with the limit. A different test starts at the same forest and works
from leaves to root for a specified limit. Keep legal rows. Charge
\emph{all} non-tail powers to the site at their current values and
reject negative remaining room. A decrease outside the tail earns
no credit. For each row cap non-tail entries at their old powers, and
child slots at their remaining room or $U_i$, whichever is smaller.
Write $M_j$ for the sum of the $j$ largest eligible nonparent caps,
padding with zeros. The minimum needed at the parent is
\[
  \begin{cases}
    0 & M_{f_i}\ge E_i,\\
    \max\{a_i,E_i-M_{f_i-1}\} & M_{f_i}<E_i .
  \end{cases}
\]
Indeed using the parent displaces at most one chosen slot and leaves at
most $f_i-1$ others. Reject if this amount exceeds its remaining room
or $U_i$. Otherwise use it as the parent cap, apply the forward fill
and debit that slot. Failure of this restricted test is inconclusive.

For two identical $(6,2,3)$ rows on three slots the flow gives
$(2,3,1)$ and $(2,1,3)$, with peak 4. Direct rounding gives two
$(2,2,2)$ rows. The restricted test reserves both 3s, leaving at most
1 in each of the last two slots for the opposite row. It fails at 4.
In the enumeration the test succeeded at the optimum in 112,271 cases
but missed nine optima attained directly. At the direct schedule's
own peak it failed 16 times. Neither procedure subsumes the other.

\section{A local workplace replay}\label{sec:work}

\paragraph{Question and sample.}
Would a reserve test settle any decision left open by the twelve simple
schedules? This retrospective exercise uses selected requests and
constructed power limits. It is separate from the proof. Only aggregate
results are reported. The underlying records and the daily certificates
have been checked locally, without independent external verification.

After a US pilot on 9--13 September 2019, a local protocol fixed the
main comparison and exclusions before the validation outcomes were
inspected. The restricted tree test was specified separately at that
stage. Neither protocol was publicly registered. We used the twenty
weekdays from 7 October to 1 November 2019 at the US workplace
\cite{nrel} and the twenty from 3 to 28 June 2024 in the Utrecht office
data \cite{utrecht}. We processed records in source order, counting one
exact US duplicate twice, and used the source clock. We rounded each window
inward to complete 15-minute slots from midnight and treated delivered
energy rounded to the nearest Wh (ties to even) as an exact hypothetical
request. Its value in Wh times
four gives $E_i$ in watts.

Set $a_i=1{,}250$~W. For US sessions assume $U_i=3{,}300$~W if the
recorded peak was below 4.95~kW and $6{,}600$~W otherwise. In Utrecht
assume $11{,}000$~W per vehicle as a sharing scenario. Each site-day has
one flat limit and no background load. We know the windows in advance.

Of 40,979 US source records, 26,391 lacked a classifiable start date
and cannot be assigned to days. Of 1,038 dated records in the US window
we excluded, in order, 4 with missing or other-day ends, 11 with missing
or nonpositive energy or peak, 3 with no full slot, 1 below one minimum
and 76 above the window maximum. In Utrecht 2 of 1,920 had no full
slot and 154 exceeded that maximum. Thus 230 of the 251 exclusions
concern requests that the modeled windows could not deliver.
Only one of the 2,707 retained requests had $E_i<2a_i$.

\paragraph{Local certificates.}
At the rational lower bound $H$ we sought binary activity indicators
$z_{it}$ and continuous powers with $a_i z_{it}\le y_{it}\le U_i z_{it}$,
exact energies, availability and the station limit. HiGHS 1.12.0 used
one thread, seed zero, no warm start and a 30-second limit per call.
Given proposed active sets, exact residual transportation reconstructed
the powers. For each of the 40 daily models a legal schedule attained
the value of a cut in \eqref{eq:H}. A separately written local checker
verified these equalities using rational arithmetic. The conclusion
is conditional on the selected inputs. In a later check retaining only
the first US record per station and start time, three daily inputs
changed and all three still attained their own $H$.

\begin{table}[htbp]
\centering
\caption{Local replay, twenty weekdays per source \cite{nrel,utrecht}.
Gaps are daily best simple peaks minus $\lceil H\rceil$ in W.
The last column counts daily models with matching schedules and cuts.}
\label{tab:sites}
\begin{tabular}{lrrrrr}
\toprule
Source & Retained & Excluded & Median gap & Max.\ gap & At $H$\\
\midrule
US workplace & 943 & 95 & 61.5 & 353 & 20\\
Utrecht & 1,764 & 156 & 25.0 & 253 & 20\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Decisions.}
For each day use limits $\lceil H\rceil$ plus
$-1,0,100,250,500,1250,2475,2500$~W. These 320 queries share days.
The mixture cut ruled out all 40 lowest limits, the box cut 29.
Of 280 feasible queries, the first departure pass settled 16 and the
best of twelve settled 231. The remaining 49 were verified by separate
mixed-integer calls at those limits with exact schedule checks.
These 49 exclude the reference calls at $H$.

Using the union of available slots for $T$, the thresholds $H+2m$,
$H+2m(1-1/T)$ and $H+B(1-1/T)$ settled 40, 80 and 80 feasible
queries. The exploratory pooled test at $K_B$ settled 81 and direct
rounding at $H$ settled 119. All these successes were covered by the
simple rules. The reserve tests saved \emph{zero} of the 49 fallback
calls. For every day the best simple peak was below $K_B$. Also,
$T\ge2$ gives a uniform reserve of at least 625~W, whereas the rules
stayed below $H+354$~W (Table~\ref{tab:sites}). Thus the same rules
cover every flat limit certified by these reserve tests on these inputs.

The separate restricted tree test settled 160 feasible queries,
including one where the rules exceeded the limit by 3~W. An exploratory extra
reverse and forward pass per order removed that difference and reduced
the outstanding count from 49 to 34. This comparison measures neither
elapsed time saved nor operating costs. It gives no evidence of an
advantage in service.

\section{Limits and reproducibility}\label{sec:limits}

The model concerns promises under declared controls. Delivered energy
need not be requested energy, and recorded peaks do not identify
hardware bands. A schedule for selected feasible sessions cannot
establish service for the excluded ones. There is no random sampling
model for sites, days or diagnostic limits.

Commanded current, actual power and slot averages differ
\cite{lee,brinkel}. If limits govern averages and switching within every
slot is unrestricted, duty cycling permits every average in $[0,U_i]$.
With only the last activation allowed to be partial, the opening example
has minimum peak 1~kW in slot averages, attained by 1 and 0.9~kW.
Using at least two slots requires a full activation. With a discrete
menu $\{0,1,M\}$, $M>2$, and energy $M$ in two unit slots, both legal
choices require $M$ in one slot. Their mean peaks at $M/2$. No multiple
of the minimum alone works uniformly over these menus. Tapering,
restart failures, uncertain departures, instantaneous limits under
pulsed charging and multiple feeders require separate treatment.

\paragraph{Reproduction.}
The source directory \texttt{anc/} contains the programs, generators
and expected results. From the extracted root run
\mbox{\texttt{shasum -a 256 -c anc/sha256.log}} to check the files.
Run \texttt{cd anc} followed by \mbox{\texttt{python3 -E -B check.py all}}
with Python 3.9 or later. See \texttt{index.json} there for the proof
guide and \texttt{sources.json} for the data sources.

The workplace replay requires separate access to the cited originals
under their terms. Use \texttt{dataSet\_Oct2021.csv} \cite{nrel}
and the session file of Utrecht version 2 \cite{utrecht}. The US working
copy came from a mirror and matched the pilot file's SHA-256 after
normalizing line endings. Apply the selection
and model of \Sec{sec:work}, retain source order for ties, and compare
each legal peak with its exact cut. Individual inputs, transformations
and certificates are excluded from the archive. The aggregate table
alone cannot verify their derivation. Credit for the US data goes to
DOE/NREL/ALLIANCE and for Utrecht to de Bont et al.\ (\href{https://creativecommons.org/licenses/by-nc-sa/4.0/}{\mbox{CC BY-NC-SA 4.0}}).
No endorsement is implied.

\section*{Contributions and use of AI}
Adrián Castro commissioned the study and directed its scope and review.
Preliminary work supplied the question, a conjecture, a proposed forest
approach and a pilot. OpenAI Codex developed the proofs, searched the
literature, wrote and ran the code, analyzed the results and drafted
and revised the text. ChatGPT 6.3 Astra Pro reviewed earlier drafts
and synthetic checks, identified prior work and suggested the final
contradiction in Lemma~\ref{lem:local}. It received no workplace
records. No independent human verification or peer review is claimed.


\begin{thebibliography}{99}
\raggedright
\bibitem{st} D. B. Shmoys and É. Tardos.
An approximation algorithm for the generalized assignment problem.
\emph{Mathematical Programming} 62 (1993), 461--474.
\doi{10.1007/BF01585178}.

\bibitem{sv} E. V. Shchepin and N. Vakhania.
An optimal rounding gives a better approximation for scheduling unrelated
machines. \emph{Operations Research Letters} 33 (2005), 127--133.
\doi{10.1016/j.orl.2004.05.004}.

\bibitem{murota} K. Murota and A. Tamura.
Shapley--Folkman-type theorem for integrally convex sets.
\emph{Discrete Applied Mathematics} 360 (2025), 42--50.
\doi{10.1016/j.dam.2024.08.015}. See \arxiv{2305.15125v2}.

\bibitem{berczi} K. Bérczi, S. Liu, V. Reis and J. Tarnawski.
Weighted equitability and matroid-constrained discrepancy.
Preprint (2026). \arxiv{2608.13983v1}.

\bibitem{bamas} É. Bamas, A. Lindermayr, N. Megow,
L. Rohwedder and J. Schlöter.
Santa Claus meets makespan and matroids: Algorithms and reductions.
\emph{SODA} (2024), 2829--2860.
\doi{10.1137/1.9781611977912.100}. See \arxiv{2307.08453v1}.

\bibitem{knuth} D. E. Knuth. Two-way rounding.
\emph{SIAM Journal on Discrete Mathematics} 8 (1995), 281--290.
\doi{10.1137/S0895480194264757}.

\bibitem{doerr} B. Doerr, T. Friedrich, C. Klein and R. Osbild.
Unbiased matrix rounding. \emph{SWAT}, LNCS 4059 (2006), 102--112.
\doi{10.1007/11785293_12}.

\bibitem{budish} E. Budish, Y.-K. Che, F. Kojima and P. Milgrom.
Designing random allocation mechanisms: Theory and applications.
\emph{American Economic Review} 103 (2013), 585--623.
\doi{10.1257/aer.103.2.585}.

\bibitem{alinia} B. Alinia, M. H. Hajiesmaili and N. Crespi.
Online EV charging scheduling with on-arrival commitment.
\emph{IEEE Transactions on Intelligent Transportation Systems}
20 (2019), 4524--4537. \doi{10.1109/TITS.2018.2887194}.

\bibitem{schoot18} M. H. H. Schoot Uiterkamp, T. van der Klauw,
M. E. T. Gerards and J. L. Hurink.
Offline and online scheduling of electric vehicle charging with a
minimum charging threshold. \emph{IEEE SmartGridComm} (2018), 1--6.
\doi{10.1109/SmartGridComm.2018.8587556}.

\bibitem{schoot25} M. H. H. Schoot Uiterkamp.
Symmetric separable convex resource allocation problems with structured
disjoint interval bound constraints.
\emph{INFORMS Journal on Computing} 37 (2025), 1500--1517.
\doi{10.1287/ijoc.2023.0263}. Theorem numbering from \arxiv{2307.15459v1}.

\bibitem{danner} D. Danner, J. Seidemann, M. Lechl and H. de Meer.
Flexibility disaggregation under forecast conditions.
\emph{ACM e-Energy} (2021), 27--38.
\doi{10.1145/3447555.3464851}.

\bibitem{lauro} B. Cavalcanti Lauro, M. Mihalák, F. Schlembach and E. Smirnov.
Scheduling electric-vehicle charging under grid capacity and minimum
charge rates. \emph{ATMOS}, OASIcs 147 (2026), 9:1--9:17.
\doi{10.4230/OASIcs.ATMOS.2026.9}.

\bibitem{saner} C. B. Saner. Bisect-Index-Choose: A fast and exact
algorithm for EV charging under minimum charging rates.
Preprint (2026). \arxiv{2611.10902v1}.

\bibitem{permu} K. Mukhi and A. Abate.
An exact characterisation of flexibility in populations of electric vehicles.
\emph{IEEE CDC} (2023), 6582--6587.
\doi{10.1109/CDC49753.2023.10383521}. See \arxiv{2306.16824v1}.

\bibitem{poly} K. Mukhi, G. Loho and A. Abate.
Exact characterization of aggregate flexibility via generalized polymatroids.
\emph{IEEE Transactions on Smart Grid} 17 (2026), 2131--2142.
\doi{10.1109/TSG.2026.3659513}. See \arxiv{2503.23458v2}.

\bibitem{wins} L. Winschermann, A. Antoniadis, M. E. T. Gerards,
G. Hoogsteen and J. Hurink.
Relating electric vehicle charging to speed scaling with job-specific
speed limits. \emph{Operations Research} 74 (2026), 1165--1186.
\doi{10.1287/opre.2024.1044}. See \arxiv{2309.06174v4}.

\bibitem{angulo} G. Angulo, S. Ahmed and S. S. Dey.
Semi-continuous network flow problems.
\emph{Mathematical Programming} 145 (2014), 565--599.
\doi{10.1007/s10107-013-0675-7}.
\href{https://optimization-online.org/wp-content/uploads/2012/04/3449.pdf}{Working version}, p.~19.

\bibitem{vujanic} R. Vujanic, P. Mohajerin Esfahani, P. J. Goulart,
S. Mariéthoz and M. Morari.
A decomposition method for large scale MILPs, with performance guarantees
and a power system application. \emph{Automatica} 67 (2016), 144--156.
\doi{10.1016/j.automatica.2016.01.006}.

\bibitem{chong} K.-M. Chong. A note on Rado's theorem.
\emph{Journal of the Australian Mathematical Society, Series A}
26 (1978), 86--88. \doi{10.1017/S1446788700011551}.

\bibitem{klein} B. Doerr and C. Klein.
Unbiased rounding of rational matrices.
\emph{FSTTCS}, LNCS 4337 (2006), 200--211.
\doi{10.1007/11944836_20}.

\bibitem{nrel} C. Neuman, A. Meintz and M. Jun. Workplace charging data.
National Renewable Energy Laboratory (2022). \doi{10.7799/1838140}.
See also \href{https://www.govinfo.gov/content/pkg/GOVPUB-E9-PURL-gpo184523/pdf/GOVPUB-E9-PURL-gpo184523.pdf}{\emph{Workplace Charging Data Collection and Behavior}},
NREL/TP-5400-77515 (2021), 2--3.

\bibitem{utrecht} K. de Bont et al. Electric vehicle charging session data
of large office parking lot. 4TU.ResearchData, version 2 (2025).\newline
\doi{10.4121/80ef3824-3f5d-4e45-8794-3b8791efbd13.v2}.

\bibitem{lee} Z. J. Lee et al.
Adaptive charging networks: A framework for smart electric vehicle charging.
\emph{IEEE Transactions on Smart Grid} 12 (2021), 4339--4350.
\doi{10.1109/TSG.2021.3074437}.

\bibitem{brinkel} N. Brinkel et al.
Enhancing smart charging in electric vehicles by addressing paused and
delayed charging problems.
\emph{Nature Communications} 15 (2024), 5089.
\doi{10.1038/s41467-024-48477-w}.
\end{thebibliography}
\end{document}